\documentclass[11pt]{article}
\usepackage[a4paper,left=25mm,right=25mm,top=22mm,bottom=23mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{array,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Bounded-degree recognition of intermediate fields}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Bounded-Degree Recognition of Intermediate Fields},
  pdfkeywords={Galois extensions, profinite groups, boundedness, subfield embeddings}}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{notprecedesorcurly}{22E0}
  \pdfglyphtounicode{productdisplay}{220F}
  \pdfglyphtounicode{producttext}{220F}
  \pdfglyphtounicode{braceleftbig}{007B}
  \pdfglyphtounicode{bracerightbig}{007D}
  \pdfglyphtounicode{intersectiondisplay}{22C2}
  \pdfglyphtounicode{tfm:txsyb/N}{2115}
  \pdfglyphtounicode{tfm:txsy/P}{1D4AB}
  \pdfglyphtounicode{nequal}{2260}
  \pdfglyphtounicode{uniontext}{22C3}
  \pdfglyphtounicode{intersectiontext}{22C2}
  \pdfglyphtounicode{uniondisplay}{22C3}
  \pdfglyphtounicode{summationdisplay}{2211}
  \pdfglyphtounicode{summationtext}{2211}
  \pdfglyphtounicode{circleplusdisplay}{2A01}
  \pdfglyphtounicode{circleplustext}{2295}
  \pdfglyphtounicode{mapsto}{21A6}
  \pdfglyphtounicode{arrowhookleft}{21AA}
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{parenleftBig}{0028}
  \pdfglyphtounicode{parenrightBig}{0029}
  \pdfglyphtounicode{parenleftbigg}{0028}
  \pdfglyphtounicode{parenrightbigg}{0029}
  \pdfglyphtounicode{parenleftBigg}{0028}
  \pdfglyphtounicode{parenrightBigg}{0029}
  \pdfglyphtounicode{tfm:txsyb/A}{1D538}
  \pdfglyphtounicode{tfm:txsyb/C}{2102}
  \pdfglyphtounicode{tfm:txsyb/D}{1D53B}
  \pdfglyphtounicode{tfm:txsyb/F}{1D53D}
  \pdfglyphtounicode{tfm:txsyb/P}{2119}
  \pdfglyphtounicode{tfm:txsyb/Q}{211A}
  \pdfglyphtounicode{tfm:txsyb/Z}{2124}
  \pdfglyphtounicode{tfm:txsy/C}{1D49E}
  \pdfglyphtounicode{tfm:txsy/D}{1D49F}
  \pdfglyphtounicode{tfm:txsy/H}{210B}
  \pdfglyphtounicode{tfm:txsy/K}{1D4A6}
  \pdfglyphtounicode{tfm:txsy/M}{2133}
  \pdfglyphtounicode{tfm:txsy/N}{1D4A9}
  \pdfglyphtounicode{tfm:txsy/S}{1D4AE}
  \pdfglyphtounicode{tfm:txsy/T}{1D4AF}
  \pdfglyphtounicode{tfm:txsy/U}{1D4B0}
\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\prof}{\mathcal P}
\newcommand{\subc}{\preccurlyeq}
\newcommand{\nsubc}{\npreccurlyeq}
\newcommand{\normo}{\mathrel{\trianglelefteq_{\!o}}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\im}{im}

\renewcommand{\bibfont}{\fontsize{9.5pt}{11.5pt}\selectfont}
\begin{document}
\title{Bounded-Degree Recognition of Intermediate Fields}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(M/k\) be a possibly infinite Galois extension. We ask when one can detect embeddings between intermediate fields by comparing the isomorphism classes of their subfields of bounded degree over \(k\). A uniform degree bound exists exactly when the Galois group has an open abelian subgroup and finite exponent. This is also the criterion for every finite intermediate field to be generated by subfields of uniformly bounded degree. We determine the two worst-case bounds when an open normal abelian subgroup has index \(h=p^d\) and exponent dividing \(q=p^a\), with \(p\) prime and \(a,d\ge1\). The maxima are \(q^h\) for generation and \(q^{\max\{h,h(d-1)+1\}}\) for recognition, and occur together over \(\Q\). We also construct two nonisomorphic degree-\(32\) number fields, each requiring degree eight for generation, whose proper subfields admit an inclusion-preserving matching by isomorphism type.
\end{abstract}


\section{Introduction}

Let \(E\) and \(F\) be extensions of a field \(k\). Suppose that each subfield of \(E\) of degree at most \(D\) over \(k\) admits a \(k\)-embedding into \(F\). Must \(E\) itself embed into \(F\)? Even if the small subfields generate \(E\), the chosen embeddings may disagree on intersections or fail to preserve relations between generators. We ask when a single cutoff works for every pair of intermediate fields in a given Galois extension.

Fix an algebraic Galois extension \(M/k\). All subfields contain \(k\), and all field embeddings and isomorphisms are over \(k\). For \(k\subseteq E\subseteq M\) and \(D\ge1\), write \([L]_k\) for the \(k\)-isomorphism class of \(L\) and put
\[
 E_{\le D}=k\bigl(L:\ k\subseteq L\subseteq E,\ [L:k]\le D\bigr),\qquad
 \prof_D(E)=\{[L]_k:\ k\subseteq L\subseteq E,\ [L:k]\le D\}.
\]
The first expression is a compositum inside \(E\). The second, the \emph{degree-\(D\) profile}, records only isomorphism classes, with no multiplicities or choices of embeddings. Define the \emph{generation degree} \(b(M/k)\) and the \emph{recognition degree} \(c(M/k)\) as the least positive integers \(D\) for which the respective conditions below hold for all finite intermediate fields \(E,F\).
\begin{align}
 E_{\le D}&=E,\label{e:b}\\
 E\hookrightarrow F&\quad\Longleftrightarrow\quad \prof_D(E)\subseteq\prof_D(F).
 \label{e:c}
\end{align}
Use \(\infty\) if there is no such integer. Both tests include nonnormal fields.

For instance, there are two nonisomorphic number fields of degree \(32\) whose proper subfields can be matched bijectively, preserving the inclusion order in both directions and the isomorphism type of each subfield. Each field is generated by its subfields of degree at most eight, and neither is generated in smaller degree (Proposition~\ref{ex:128}). The matching records multiplicities and inclusions, yet it cannot come from an embedding of one field into the other.

\Needspace{13\baselineskip}
\begin{theorem}[Classification]\label{t:main}
For an algebraic Galois extension \(M/k\), the following conditions are equivalent.
\begin{enumerate}
\item The generation degree \(b(M/k)\) is finite.
\item The recognition degree \(c(M/k)\) is finite.
\item There is a finite Galois intermediate field \(K/k\) for which \(M/K\) is abelian and \(\Gal(M/K)\) has finite exponent.
\item The profinite group \(\Gal(M/k)\) has an open abelian subgroup and has finite exponent.
\end{enumerate}
The optimal degrees are unchanged if arbitrary intermediate fields are allowed in \eqref{e:b} and \eqref{e:c}. In all cases \(b(M/k)\le c(M/k)\).
\end{theorem}

Here an open subgroup is one containing the pointwise stabilizer of some finite Galois stage. Finite exponent means that \(g^e=1\) for a single positive integer \(e\) and every group element \(g\). For example, adjoining all positive fourth roots of odd primes to \(\Q(i)\) gives a field with \(b=c=4\) over \(\Q\) (Example~\ref{ex:rad}). At the opposite extreme, if the Galois group is a countably infinite direct power of any nonabelian finite group, every \(D\) admits finite intermediate fields \(F\subsetneq E\) with \(\prof_D(E)=\prof_D(F)\).

\begin{theorem}[Sharp bounds for prime-power parameters]\label{t:sharp}
Fix a prime \(p\), integers \(a,d\ge1\), and \(q=p^a,\ h=p^d\). Among all Galois extensions whose group has an open normal abelian subgroup of index \(h\) and exponent dividing \(q\),
\begin{equation}\label{e:sharp}
       \max b(M/k)=q^h,\qquad
       \max c(M/k)=q^{\max\{h,\,h(d-1)+1\}}.
\end{equation}
Both maxima occur together, even if one restricts to finite Galois extensions of \(\Q\), and also if one restricts to infinite Galois extensions of \(\Q\).
\end{theorem}

For \(p=q=2\) and \(h=4\), the maxima are \(16\) and \(32\). For fixed \(p,a\) and \(d\ge2\), the examples attaining both satisfy \(c=b^{d-1+1/h}\). Thus no polynomial in the generation degree controls the recognition degree.

\subsection{Previous work}

Gal and Grizzard \cite[p.~656]{GG} call an infinite extension \emph{bounded} if its generation degree is finite. Their Galois boundedness condition imposes \eqref{e:b} only for finite Galois intermediate fields. They classify boundedness for the compositum of all degree-\(n\) extensions of a number field and exhibit a difference between the two conditions \cite[Theorems~1.2--1.3 and Corollary~1.2]{GG}. Checcoli and Zannier \cite{CZ} and Checcoli \cite{Che} study the relationships with local degrees, finite exponent and containment in a compositum of bounded-degree extensions. For infinite abelian extensions of \(\Q\), the equivalence of bounded generation and finite exponent follows from \cite[Theorems~1.2 and~1.5]{Che}.

Two classical group-theoretic formulations are useful here. For finite groups, generation is measured by the indices of meet-irreducible subgroups, called primitive subgroups by Johnson \cite[p.~562]{Johnson}. The separating overgroups used for recognition are the witnesses of con-separation of Bogopolski and Bux \cite[\S4]{BB}. Their Lemma~4.1 relates the existence of a witness to detection in a finite quotient. We ask for a uniform bound on the index of such an overgroup for \emph{all} pairs in all finite quotients.

Our classification allows nonnormal intermediate fields, arbitrary base fields and nonsplit group extensions. The key to necessity is a lower bound for products of different nonabelian groups (Section~\ref{s:necessity}). For sufficiency, we express simultaneous conjugation as a system of equations in an abelian group. Counting independent conditions on a graph bounds the cost of preserving inconsistency (Section~\ref{s:upper}). The same graph yields the extremal examples in Section~\ref{s:sharp}. We return to the number fields above in Section~\ref{s:examples}.

\section{From subfields to finite quotients}\label{s:prelim}

For subgroups \(H,J\) of a group \(G\), write \(J\subc H\) if \(J\subseteq gHg^{-1}\) for some \(g\in G\). For a profinite group \(\Gamma\), define \(b(\Gamma)\) and \(c(\Gamma)\) as the least positive integers \(D\) satisfying the following respective tests. All subgroups in the tests are open.
\begin{align}
 b:\quad & H=\bigcap_{\substack{H\le U\le\Gamma\\ [\Gamma:U]\le D}} U
             \qquad\text{for every }H,\label{e:groupb}\\
 c:\quad & J\nsubc H\quad\Longrightarrow\quad
       \exists\, U\ge H\quad [\Gamma:U]\le D,\quad J\nsubc U .
       \label{e:groupc}
\end{align}
Again allow infinity. In \eqref{e:groupb} we must separate each \(x\notin H\) from \(H\). In \eqref{e:groupc} we need one overgroup containing no conjugate of \(J\). For a finite nontrivial \(G\), \(b(G)\) is the largest index of a proper subgroup which cannot be expressed as an intersection of strictly larger subgroups. Indeed such a subgroup must itself occur in \eqref{e:groupb}, and all other subgroups can be decomposed recursively \cite{Johnson}.

\begin{proposition}\label{p:transfer}
For \(u=b,c\), one has
\[
 u(M/k)=u(\Gal(M/k)),\qquad
 u(\Gamma)=\sup_{N\normo\Gamma} u(\Gamma/N),
\]
where \(N\normo\Gamma\) denotes an open normal subgroup. The tests remain equivalent with the same \(D\) if \(H,J\) range over all closed subgroups and \(U\) remains open. Moreover, \(b(\Gamma)\le c(\Gamma)\).
\end{proposition}
\begin{proof}
Let \(\Gamma=\Gal(M/k)\), \(E=M^H\), \(F=M^J\). Every embedding \(E\hookrightarrow F\) extends to an automorphism of an algebraic closure of \(k\) and hence restricts to an automorphism of \(M\), by normality. Thus \(E\hookrightarrow F\) if and only if \(J\subc H\). The fields of degree at most \(D\) inside \(E\) are the \(M^U\) in \eqref{e:groupb}. The subgroup fixing their compositum is the intersection there. For each such \(U\), the field \(M^U\) fails to embed in \(F\) exactly when \(J\nsubc U\). These arguments apply to arbitrary intermediate fields.

The two tests pass to quotients using preimages, since every overgroup of a preimage contains the kernel. Conversely any finite collection of open subgroups can be treated in a common finite quotient, by factoring out the intersection of their cores. This proves the supremum formula.

For a closed subgroup \(H\) one has \(H=\bigcap_N HN\) over the open normal subgroups. This extends \eqref{e:groupb} immediately. If \(J\subc HN\) for every \(N\), the nonempty closed sets
\[
           \{g\in\Gamma:\ J\le g(HN)g^{-1}\}
\]
have the finite intersection property. Compactness gives \(J\subc H\). Thus a failure of conjugate containment descends to some finite quotient, where a witness of index at most \(D\) lifts to the required \(U\). This proves the closed-subgroup assertion.

Finally let \(H\) be open and let \(H_0\) be the intersection in \eqref{e:groupb}. If \(H_0>H\), its index is strictly smaller, so \(H_0\nsubc H\). Yet \(H_0\) lies in every candidate \(U\) of index at most \(D\), contradicting \eqref{e:groupc} for \(J=H_0\).
\end{proof}

In field terms any failure of generation at degree \(D\) produces the particularly simple pair
\begin{equation}\label{e:collapse}
       E_{\le D}\subsetneq E,\qquad
       \prof_D(E_{\le D})=\prof_D(E)
\end{equation}
with \(E\) finite. Conversely, when a recognition bound holds, equality of profiles detects isomorphism even for infinite intermediate fields. Indeed, compose embeddings in the two directions and extend the resulting self-embedding of \(E\) to an automorphism \(g\) of \(M/k\). For every finite Galois stage \(L/k\) in \(M\), the inclusion \(g(E\cap L)\subseteq E\cap L\) is an equality by degree. Taking the union gives \(g(E)=E\). The composite is therefore onto, so the second embedding is an isomorphism.

For finite groups Lemma~\ref{l:hereditary} also follows from the restriction property of primitive subgroups \cite[Proposition~24]{BER}.
\Needspace{5\baselineskip}
\begin{lemma}\label{l:hereditary}
If \(S\) is a closed subgroup of \(\Gamma\), then \(b(S)\le b(\Gamma)\).
\end{lemma}
\begin{proof}
Let \(H\) be open in \(S\) and \(x\in S\setminus H\). As \(H\) is closed in \(\Gamma\), Proposition~\ref{p:transfer} supplies an open overgroup \(U\) of \(H\) in \(\Gamma\) excluding \(x\), of index at most \(b(\Gamma)\) when this is finite. Use \(S\cap U\) in \(S\). Its index is at most \([\Gamma:U]\).
\end{proof}

\medskip
\noindent\textbf{Computing the recognition degree.}
For a nontrivial finite group \(G\), the counterpart of the description of \(b(G)\) by meet-irreducible subgroups is
\begin{equation}\label{e:maximal}
 c(G)=\max\bigl\{[G:H]:\ \exists\,J\le G,\ J\nsubc H
       \ \text{and}\ J\subc U\ \text{for every }H<U\le G\bigr\}.
\end{equation}
For a pair on the right, only \(H\) itself can separate it. Conversely, given any failure \(J\nsubc H_0\), enlarge \(H_0\) to a subgroup \(H\) maximal subject to \(J\nsubc H\). This gives a separating overgroup counted on the right. In field terms, it suffices to look for failures of embedding that disappear on every proper subfield of the source.

\section{Why an open abelian subgroup is necessary}\label{s:necessity}

Two precedents are useful. Checcoli uses a central hyperplane in a product of extraspecial groups and an obstruction from intersections of small-index subgroups \cite[Propositions~2.1 and~2.3, \S3.3]{Che}. Gal and Grizzard treat a product of dihedral groups with an extra cyclic factor \cite[Lemma~5.1]{GG}. The next bound permits different factors and does not require the chosen elements to be central.

\begin{lemma}\label{l:mixed}
Let \(G_1,\ldots,G_t\) be finite groups, \(t\ge1\), and let \(a_i\in [G_i,G_i]\) have the same prime order \(p\). Write \(r_i\) for the least dimension of an irreducible complex representation of \(G_i\) on which \(a_i\) acts nontrivially. Then
\[
             b(G_1\times\cdots\times G_t)\ \ge\
                1+\prod_{i=1}^t r_i\ \ge\ 1+2^t.
\]
\end{lemma}
\begin{proof}
In \(G=\prod_i G_i\) identify each \(a_i\) with its copy in the \(i\)-th factor. Inside \(C=\prod_i\langle a_i\rangle\), use the subgroup
\[
       H=\bigl\{\textstyle\prod_i a_i^{z_i}:\ \sum_i z_i=0
                                      \text{ in }\F_p\bigr\}.
\]
Let \(U\ge H\) exclude \(a_1\). The basis vector of the identity coset in \(\C[G/U]\) is fixed by \(H\) and moved by \(a_1\). Its decomposition into \(C\)-eigenspaces therefore has a nonzero component with character trivial on \(H\) and nontrivial on \(a_1\). This character has the same nontrivial value on every \(a_i\).

Some irreducible \(G\)-summand contains this character on restriction to \(C\). The summand is a tensor product of irreducibles of the factors \cite[\S3.2]{Serre}. In the \(i\)-th representation \(a_i\) acts nontrivially, so it has dimension at least \(r_i\ge2\), since linear characters kill commutators. The constant functions supply an additional trivial summand. Hence every such \(U\) has index at least \(1+\prod_i r_i\). Any intersection recovering \(H\) has to exclude \(a_1\).
\end{proof}

Write \(\Omega(n)\) for the number of prime factors of \(n\) counted with multiplicity, and \(\pi(D)\) for the number of primes at most \(D\).

\begin{proposition}\label{p:virtual}
If \(b(\Gamma)\le D\) with \(D\ge2\), then \(\exp(\Gamma)\) divides \(\lcm(1,\ldots,D)\). There is an open normal abelian subgroup of index at most
\begin{equation}\label{e:index}
 (D!)^{\,(\Omega(D!)-1)\pi(D)\lfloor\log_2(D-1)\rfloor}.
\end{equation}
If \(D=1\) then \(\Gamma\) is trivial.
\end{proposition}
\begin{proof}
For every nonidentity element, \eqref{e:groupb} with \(H=1\) in the closed-subgroup version supplies an open subgroup of index at most \(D\) missing it. The coset actions therefore give a continuous embedding
\[
              (f_i)_i:\Gamma\longrightarrow\prod_i G_i,
                      \qquad G_i\le S_{n_i},\quad n_i\le D .
\]
This gives the exponent assertion and the case \(D=1\).

Starting with \(N=\Gamma\), whenever \(N\) is nonabelian choose a coordinate with nonabelian image on \(N\) maximizing
\[
                           \Omega(|f_i(N)|),
\]
and replace \(N\) by \(N\cap\ker f_i\). At each step such an image exists by injectivity, the index cost is at most \(D!\), and the subgroup remains open and normal in \(\Gamma\).

The maximum never increases. Consider consecutive steps for which its value stays at \(u\), and write \(N_0\) for the subgroup at their start. For every selected coordinate \(i\) within these steps, \(f_i(N)=f_i(N_0)\) at the moment of selection. Indeed, the latter contains the former, is nonabelian, and its order has at most \(u\) prime factors with multiplicities. Proper containment would strictly increase this number.

Consequently \(N_0\) surjects onto the product of the selected images for every finite initial segment of these steps. Having realized a tuple in the earlier coordinates, one adjusts the next coordinate by multiplying by an element of their common kernel in \(N_0\). That kernel is exactly the current \(N\).

Each selected image has a commutator subgroup with an element of prime order at most \(D\). If more than \(\pi(D)\lfloor\log_2(D-1)\rfloor\) images were selected at level \(u\), some prime would occur more than \(\lfloor\log_2(D-1)\rfloor\) times. Lemma~\ref{l:mixed} would give a finite quotient of \(N_0\) with generation degree greater than \(D\), contradicting Lemma~\ref{l:hereditary} and Proposition~\ref{p:transfer}. The possible values \(u\) lie between \(2\) and \(\Omega(D!)\). Thus the procedure stops at an abelian group within the index bound \eqref{e:index}.
\end{proof}

\subsection{An infinite direct product after a finite base extension}

\begin{theorem}\label{t:power}
Suppose \(\Gamma\) embeds continuously in a product of finite groups of uniformly bounded order. If \(\Gamma\) has no open abelian subgroup, there are an open normal subgroup \(N\), a closed subgroup \(T\le N\) normal in \(\Gamma\), and a nonabelian finite group \(S\) such that
\[
                             N/T\simeq S^{\N}
\]
as topological groups.
\end{theorem}
\begin{proof}
For each open normal subgroup consider the largest order of a nonabelian coordinate image. It exists, since every such subgroup is nonabelian. Choose \(N\) minimizing this largest order, say \(u\). The value stays \(u\) on every smaller open normal subgroup. Choose a coordinate attaining \(u\), intersect with its kernel, and repeat. Each selected coordinate has the same image on the current subgroup as on \(N\). The tuple argument in Proposition~\ref{p:virtual} applies indefinitely. Infinitely many selected images have one isomorphism type \(S\). Project onto those coordinates. The image of \(N\) is dense by finite surjectivity and closed by compactness. The kernel \(T\) is the intersection of \(N\) with kernels of maps defined on \(\Gamma\), hence normal in \(\Gamma\).
\end{proof}

For \(\Gamma=\Gal(M/k)\) the corresponding fields \(K=M^N\) and \(L=M^T\) are both Galois over \(k\), with \(K/k\) finite and \(\Gal(L/K)\simeq S^{\N}\). For the finite stages \(L_n/K\) corresponding to the first \(n\) coordinates, Lemma~\ref{l:mixed} gives \(b(L_n/K)\ge 1+2^n\). This concerns all intermediate fields of \(L_n/K\). If no bounded-order product embedding exists, even generation on finite Galois subextensions is unbounded. Indeed a uniform bound there would separate the identity in every finite quotient by subgroups of bounded index, giving the required product embedding via coset actions.

\section{Separating subgroups up to conjugacy}\label{s:upper}

For a positive integer \(e\), write \(q(e)=\max_{p\mid e,\ p\ \mathrm{prime}}p^{v_p(e)}\) and \(q(1)=1\). Any nonzero element of a finite abelian group of exponent dividing \(e\) can be detected by a homomorphism to a cyclic group of order at most \(q(e)\). This follows by projecting to a cyclic primary factor. We call such additive homomorphisms characters.

For a finite group \(P\) let \(s(P)\) be its minimum number of generators and set
\[
       \rho(P)=\max\{1,\ s(P)-1+1/|P|\}.
\]

\begin{proposition}\label{p:sep}
Let \(A\) be an abelian normal subgroup of a finite group \(G\) with \([G:A]=h\) and \(\exp(A)\mid e\). Write \(q=q(e)\), \(\pi:G\to G/A\). Fix \(H\le G\), \(B=\pi(H)\), \(m=|B|\).
\begin{enumerate}
\item Every \(x\notin H\) can be excluded by an overgroup \(U\ge H\) of index at most \((h/m)q^m\).
\item If \(J\nsubc H\) and \(P=\pi(J)\), there is \(U\ge H\) with \(J\nsubc U\) and
\begin{equation}\label{e:sep}
                  [G:U]\le (h/m)q^{h\rho(P)}.
\end{equation}
If no conjugate of \(P\) is contained in \(B\), one may simply take \(U=AH\).
\end{enumerate}
\end{proposition}

\begin{proof}
Use additive notation in \(A\). The group \(B\) acts by conjugation on \(X=A/W\), where \(W=A\cap H\). Indeed \(A\) acts trivially on itself and \(H\) normalizes \(W\). For every \(B\)-invariant subgroup \(W'\) of \(A\) containing \(W\), one has
\begin{equation}\label{e:cost}
   (HW')\cap A=W',\qquad [G:HW']=(h/m)[A:W'].
\end{equation}

\emph{One element.} If \(x\notin AH\), use \(AH\). Otherwise \(x=a h_0\) with \(h_0\in H\) and \(a\in A\setminus W\). Choose a character on \(X\) nonzero at \(a+W\). Intersect the kernels of its \(B\)-translates and take the preimage \(W'\) in \(A\). Its index in \(A\) is at most \(q^m\), and \(HW'\) excludes \(x\).

\emph{Reducing the possible conjugators.} Take \(h/m\) representatives \(t\) for the cosets \(tAH\) in \(G\), and put \(J_t=t^{-1}Jt\). For each \(t\) we will find a \(B\)-invariant \(W_t\supseteq W\) with
\begin{equation}\label{e:one}
 [A:W_t]\le q^{m\rho(P)},\qquad
 J_t\not\le a(HW_t)a^{-1}\quad\text{for every }a\in A.
\end{equation}
This suffices, since \(U=H(\bigcap_t W_t)\) has the desired index by \eqref{e:cost}. Every \(g\in G\) has the form \(tah_0\) with \(h_0\in H\le U\), so \(J\le gUg^{-1}\) would violate \eqref{e:one}.

If \(\pi(J_t)\not\le B\), take \(W_t=A\). If \(J_t\cap A\not\le W\), use the one-element construction on any member of \((J_t\cap A)\setminus W\). Conjugating the resulting overgroup by \(A\) leaves its intersection with \(A\) unchanged.

\emph{The compatibility equations.} Suppose now \(P_t=\pi(J_t)\le B\) and \(J_t\cap A\le W\). Set \(s=s(P)\), \(r=|P|\), and choose generators \(b_1,\ldots,b_s\) of \(P_t\). Choose \(j_i\in J_t,\ h_i\in H\) over \(b_i\), and let \(d_i\in X\) be the class of \(j_i h_i^{-1}\in A\). For \(a\in A\),
\begin{equation}\label{e:affine}
   J_t\le aHa^{-1}
      \quad\Longleftrightarrow\quad
   d_i=(1-b_i)(a+W)\quad(1\le i\le s).
\end{equation}
Indeed \(a h_i a^{-1}h_i^{-1}=(1-b_i)a\) in \(A\), and the \(j_i\) together with \(J_t\cap A\) generate \(J_t\). The choices of lifts require no splitting of \(G\to G/A\).

The equations have no common solution, so \(s\ge1\). In the cokernel of the additive map
\[
          f:X\longrightarrow X^s,\qquad z\longmapsto ((1-b_i)z)_i,
\]
the class of \((d_i)_i\) is nonzero. Detect it by a character into a cyclic group \(C\) of order at most \(q\). On pulling back to \(X^s\) and taking the component characters \(\chi_i:X\to C\), we obtain
\begin{equation}\label{e:dual}
       \sum_i\chi_i((1-b_i)z)=0\quad(z\in X),
               \qquad \sum_i\chi_i(d_i)\ne0 .
\end{equation}
Define a homomorphism
\[
   \Psi:X\longrightarrow C^{B\times\{1,\ldots,s\}},
            \qquad \Psi(z)_{b,i}=\chi_i(b^{-1}z).
\]
Take \(W_t\) to be the preimage of \(\ker\Psi\) in \(A\). Acting on \(z\) by an element of \(B\) permutes the rows, so the kernel is \(B\)-invariant. Replacing \(H\) by \(HW_t\) replaces \(W\) by \(W_t\) in \eqref{e:affine}, with the same lifts. Each \(\chi_i\) vanishes on \(W_t/W\) by the row \(b=1\). A solution in \(A/W_t\) would therefore give \(\sum_i\chi_i(d_i)=0\) by \eqref{e:dual}, a contradiction.

\emph{Counting independent conditions.} Give \(B\) directed edges \(b\to bb_i\) for \(1\le i\le s\), keeping all edge labels, including opposite edges. There are \(m/r\) connected components, the cosets \(bP_t\). For \(y=\Psi(z)\), equation \eqref{e:dual} applied to \(b^{-1}z\) gives the conservation law
\[
            \sum_i\big(y_{b,i}-y_{bb_i^{-1},i}\big)=0
                         \qquad (b\in B).
\]
Choose a spanning tree in each component of the underlying multigraph. Edge values off these trees determine all tree values by successively solving at leaves. This works over any abelian group, since the coefficient of the last unknown at a leaf is \(1\) or \(-1\). The number of edges off the trees is \(ms-m+m/r\). Thus
\[
          [A:W_t]=|\im\Psi|\le q^{m(s-1)+m/r},
\]
as required in \eqref{e:one}.
\end{proof}

\begin{corollary}\label{c:general}
Suppose \(A\normo\Gamma\) is abelian of exponent dividing \(e\) and index \(h\). Put \(q=q(e)\) and \(s_h=\max(1,\lfloor\log_2 h\rfloor)\). Then
\begin{equation}\label{e:general}
 b(\Gamma)\le\max\{h,q^h\},\qquad c(\Gamma)\le hq^{h s_h}.
\end{equation}
\end{corollary}
\begin{proof}
For open \(H,J\) work modulo an open normal subgroup contained in \(A\cap H\cap J\), or in \(A\cap H\) for the generation test. The image of \(A\) still has index \(h\). If \(q\ge2\), then \(h/m\le 2^{h-m}\le q^{h-m}\), so the first bound follows from Proposition~\ref{p:sep}. It is immediate for \(q=1\). The second follows from \(\rho(P)\le s_h\), since adjoining a generator outside a subgroup at least doubles its order.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main}]
Proposition~\ref{p:transfer} gives \(b\le c\) and the assertion on infinite intermediate fields. Proposition~\ref{p:virtual} gives (1) implies (3) by Galois correspondence. Condition (3) implies (4), since an exponent for the finite quotient times one for its abelian kernel annihilates all elements. Under (4) the intersection of the finitely many conjugates of an open abelian subgroup is open, normal and abelian of finite exponent. Corollary~\ref{c:general} now gives (2).
\end{proof}

The group argument applies to every profinite group, independently of a field realization. In particular, for any family of profinite groups a uniform bound on \(b\) is equivalent to a uniform bound on \(c\). Either is equivalent to uniform bounds on the exponents and on the indices of suitable open normal abelian subgroups. The family need not be closed under subgroups or quotients. Together with \eqref{e:collapse}, the classification also shows that whenever recognition is unbounded, equal profiles of nested distinct finite fields occur at every cutoff.

\section{Optimal degrees for a prime-power index and exponent}\label{s:sharp}

Throughout this section \(h=p^d\) and \(q=p^a\) for a prime \(p\) and \(d,a\ge1\). The theorem concerns maxima over the indicated class. The index \(h\) is that of the given abelian normal subgroup and need not be the smallest abelian index.

\subsection{The two upper bounds}

\begin{proposition}\label{p:pupper}
If a profinite group \(\Gamma\) has an open normal abelian subgroup \(A\) of index \(h\) and exponent dividing \(q\), then
\[
 b(\Gamma)\le q^h,\qquad c(\Gamma)\le q^{\max\{h,h(d-1)+1\}}.
\]
\end{proposition}
\begin{proof}
The generation bound follows from Corollary~\ref{c:general}. For recognition, reduce to a finite quotient as in that corollary and use \(B,P,m\) from Proposition~\ref{p:sep}. If no conjugate of \(P\) lies in \(B\), the cost is at most \(h\le q^h\). Otherwise write \(m=p^i\), so \(|P|\le p^i\).

If \(i=d\), the prefactor in \eqref{e:sep} is one. When \(|P|=h\), we have \(s(P)\le d\), so \(h\rho(P)\le\max\{h,h(d-1)+1\}\). When \(|P|<h\), we have \(s(P)\le d-1\) and \(\rho(P)\le\max\{1,d-1\}\).

If \(1\le i<d\), then \(\rho(P)\le i\). Hence
\[
           (h/m)q^{h\rho(P)}
              \le q^{d-i+hi}\le q^{1+h(d-1)},
\]
where the last two exponents differ by \((h-1)(d-1-i)\).

Finally suppose \(i=0\). Here \(H,J\le A\). For each of the \(h\) representatives \(t\), pick a nonzero element of \((J_t+H)/H\). Pair the chosen elements, leaving at most one singleton. A pair can be detected simultaneously by a single character to \(\Z/q\Z\). For each specified nonzero element, the characters killing it form a proper subgroup of the character group. Two proper subgroups cannot cover a group. Pulling back the intersection of the chosen kernels to \(A\) yields an overgroup of \(H\) containing none of the \(J_t\). Its index in \(G\) is at most
\[
             hq^{\lceil h/2\rceil}\le q^h,
\]
since \(h=p^d\ge 2^d\ge 2d\) and \(q\ge p\).
\end{proof}

\subsection{Two modules giving equality}

Put \(R=\Z/q\Z\), \(P=(C_p)^d\) with basis \(g_1,\ldots,g_d\), and \(S=R[P]\) with its left regular action. Write \(N=\sum_{x\in P}x\in S\). We use additive groups of \(R\)-modules as normal subgroups.

Every nonzero \(P\)-stable additive subgroup of \(S^u\), \(u\ge1\), contains an element
\begin{equation}\label{e:fixed}
           p^{a-1}N v,\qquad 0\ne v\in\F_p^u .
\end{equation}
Indeed its subgroup killed by \(p\) is nonzero, and orbit counting modulo \(p\) gives a nonzero fixed element there. In each regular summand fixed vectors have constant coefficients. In \eqref{e:fixed} and below, multiplying a residue class modulo \(p\) by \(p^{a-1}\) gives a well-defined class in \(R\).

\begin{lemma}\label{l:regular}
For \(G_0=S\rtimes P\), one has \(b(G_0)=q^h\).
\end{lemma}
\begin{proof}
Every strict overgroup of the standard complement \(P\) intersects \(S\) in a nonzero \(P\)-stable subgroup. By \eqref{e:fixed} it contains \(p^{a-1}N\). Excluding this element requires the complement itself, of index \(q^h\). Apply Proposition~\ref{p:pupper}.
\end{proof}

For the second construction take the boundary map on the directed Cayley graph of \(P\) with generators \(g_i\). In group-ring notation it is
\begin{equation}\label{e:boundary}
 \partial:S^d\longrightarrow S,\qquad
        (z_i)_i\longmapsto\sum_i z_i(g_i-1),\qquad Z=\ker\partial .
\end{equation}
The image is the augmentation ideal, the elements whose coefficients sum to zero. Indeed it contains \(x-1\) for every \(x\in P\) by telescoping along a path from \(1\) to \(x\). Thus
\begin{equation}\label{e:zsize}
                   |Z|=q^{hd-(h-1)}=q^{h(d-1)+1}.
\end{equation}
For \(a=1\) this is the Gasch\"utz relation sequence modulo \(p\), written with left modules \cite[Proposition~2.8 and~(2.9)]{Yamin}. The number of independent edge values used to bound a character image in Section~\ref{s:upper} now gives the order of the entire kernel.

\begin{lemma}\label{l:extremal}
In \(G_1=Z\rtimes P\) there are nonconjugate complements \(H,J\) of \(Z\) such that \(LH\) and \(LJ\) are conjugate for every nonzero \(P\)-stable subgroup \(L\le Z\). In particular \(c(G_1)\ge |Z|\).
\end{lemma}
\begin{proof}
Let \(H=P\) be the standard complement. Since \(p^{a-1}N\) has augmentation \(p^{a-1}h=0\) in \(R\), choose \(w\in S^d\) with \(\partial w=p^{a-1}N\). In the larger group \(S^d\rtimes P\) put
\[
         J=wHw^{-1}=\{((1-g)w,g):g\in P\}.
\]
The boundary map is \(P\)-equivariant, so all the differences \((1-g)w\) lie in \(Z\). Thus \(J\) is a complement in \(G_1\). If it were conjugate to \(H\) in \(G_1\), we would have \(J=zHz^{-1}\) for some \(z\in Z\), and \(w-z\) would be fixed by \(P\). All fixed vectors in \(S^d\) have zero boundary because \(N(g_i-1)=0\). This contradicts \(\partial(w-z)=p^{a-1}N\ne0\). Equal orders exclude conjugate containment as well.

Now let \(U>H\) and \(L=U\cap Z\). This nonzero \(P\)-stable subgroup contains \(p^{a-1}Nv\) as in \eqref{e:fixed}. Choose an additive homomorphism \(\lambda:P\to\F_p\) with \(\sum_i v_i\lambda(g_i)=1\). Set
\[
              u_i=-p^{a-1}v_i\sum_{x\in P}\lambda(x)x,\qquad
              u=(u_1,\ldots,u_d).
\]
The coefficient of \(x\) in \(u_i(g_i-1)\) is \(p^{a-1}v_i\lambda(g_i)\). The coefficient of \(x\) in the \(i\)-th component of \((1-g)u\) is \(-p^{a-1}v_i\lambda(g)\). Therefore
\[
           \partial u=p^{a-1}N,\qquad
           (1-g)u=-p^{a-1}\lambda(g)Nv\in L\quad(g\in P).
\]
Thus \(z=w-u\in Z\) and \(z^{-1}Jz=uHu^{-1}\le U\). Since \(z\) centralizes \(L\), we obtain
\[
                 z^{-1}(LJ)z\le U=LH .
\]
Both sides have order \(|L|\,|P|\), so this is equality. Conversely, every nonzero \(P\)-stable \(L\le Z\) gives a strict overgroup \(LH\). Hence \eqref{e:maximal} gives \(c(G_1)\ge [G_1:H]=|Z|\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:sharp}]
The group \(G=(S\oplus Z)\rtimes P\) with diagonal action has both \(G_0\) and \(G_1\) as quotients. By Proposition~\ref{p:transfer}, Lemmas~\ref{l:regular} and~\ref{l:extremal}, and \(b\le c\), it attains both upper bounds in Proposition~\ref{p:pupper}. It is a finite \(p\)-group, so Shafarevich's solvable inverse Galois theorem \cite[Theorem~1]{SW} realizes it over \(\Q\).

For the infinite case, start with such a realization and adjoin successively cyclic degree-\(p\) subfields of \(\Q(\zeta_\ell)\) for new primes \(\ell\equiv1\bmod p\) unramified in the preceding finite stage. Infinitely many choices exist by Dirichlet's theorem. Each new subfield is totally ramified at \(\ell\) and hence linearly disjoint from that stage, since it is Galois of prime degree. The limit group is \(G\times\prod_{n\ge1} C_p\). It still surjects onto \(G\) and has an abelian normal subgroup of the prescribed index and exponent. Both equalities persist.
\end{proof}

\noindent\textbf{Relation to almost split sequences.}
For \(a=1\) the obstruction has a classical module interpretation, which we record for comparison. Put \(K=\F_p\) with trivial action, and let \(I\) be the augmentation ideal of \(S\). The elements \(g_i-1\) form a basis modulo \(I^2\), as is seen by writing \(S=K[x_1,\ldots,x_d]/(x_1^p,\ldots,x_d^p)\) with \(x_i=g_i-1\). Thus \(S^d\to I\) is a projective cover and \(Z\) is the second syzygy of \(K\). The sequence
\[
         0\longrightarrow Z\longrightarrow\partial^{-1}(KN)
                 \overset{\partial}{\longrightarrow} KN\longrightarrow 0
\]
is the almost split sequence ending in \(K\simeq KN\). Indeed, the pairing given by the coefficient of \(1\) in a product identifies \(S\) with its \(K\)-dual, so \(S\) is injective as an \(S\)-module. Since \(\partial\) kills fixed vectors, applying \(\Hom_S(K,-)\) to \(0\to Z\to S^d\to I\to0\) identifies \(\operatorname{Ext}^1_S(K,Z)\) with the one-dimensional space \(I^P=KN\). The displayed pullback is nonsplit since \(N\) has no fixed lift. The Auslander--Reiten theorem \cite[\S2]{CCM} gives an almost split sequence with these end terms, and all nonzero extension classes differ by a scalar. The explicit correction \(u\) above works over \(\Z/p^a\Z\) for every \(a\).

\section{Examples and arithmetic consequences}\label{s:examples}

\subsection{Matching proper subfields}

In a Galois realization of \(G_1\) over \(k\), let \(E=M^H\) and \(F=M^J\) for the complements in Lemma~\ref{l:extremal}. These fields are nonisomorphic of degree \(|Z|\). The overgroups of \(H\) are precisely \(LH\) for \(P\)-stable \(L\le Z\), since \(H\) maps onto \(P\). The same holds for \(J\), which induces the same action on \(Z\). Consequently
\begin{equation}\label{e:matching}
             M^{LH}\ \longleftrightarrow\ M^{LJ}
               \qquad(0\ne L\le Z,\ L\text{ stable under }P)
\end{equation}
is a bijection of proper subfields preserving and reflecting inclusion. Each pair of corresponding subfields consists of conjugates in \(M/k\) by Lemma~\ref{l:extremal}. The conjugating element can depend on \(L\).

\begin{proposition}\label{ex:128}
Let \(p=q=2,\ d\ge2,\ h=2^d\). For a realization of \(G_1\) over \(\Q\),
\[
       b(G_1)=2^{h-1},\qquad c(G_1)=[E:\Q]=[F:\Q]=2^{h(d-1)+1}.
\]
For each of \(E,F\) individually, the least degree cutoff for generation is \(2^{h-1}\).
\end{proposition}
\begin{proof}
The recognition degree follows from Proposition~\ref{p:pupper} and Lemma~\ref{l:extremal}. Write \(x_i=g_i-1\), so that
\[
 S=\F_2[x_1,\ldots,x_d]/(x_1^2,\ldots,x_d^2),\quad
 I=(x_1,\ldots,x_d),\quad N=x_1\cdots x_d.
\]
The linear terms in \(\sum_i x_i z_i=0\) force the constant coefficients of all \(z_i\) to vanish. Thus \(Z\subseteq I^{\oplus d}\), and \(NZ=0\).

For the upper bound on \(b(G_1)\), apply Proposition~\ref{p:sep}(1) with \(A=Z\) to any subgroup \(H_0\) whose projection has order \(m\). If \(m=h\), the sum of the \(h\) translates of any linear functional on a \(P\)-equivariant quotient of \(Z\) vanishes since \(N\) acts as zero. Thus at most \(h-1\) independent conditions suffice. If \(m=2^j<h\), then
\[
 \log_2\big((h/m)2^m\big)=d-j+2^j\le 1+h/2\le h-1,
\]
since \(d-j+2^j\) is nondecreasing in \(j\) and \(h\ge4\).

For the lower bound we keep the subgroup \(H\) fixed. Write \(e_i\) for the standard basis of \(S^d\). Suppose \(U=LH\) excludes \(Ne_1\in Z\). Choose an \(\F_2\)-linear form \(\varphi\) on \(S^d\) vanishing on \(L\) with \(\varphi(Ne_1)=1\). The map
\[
        T:S^d\longrightarrow S,\qquad T(v)=\sum_{g\in P}\varphi(g^{-1}v)g
\]
is \(S\)-linear by reindexing, and it kills \(L\) by stability. The augmentation of \(T(e_1)\) is \(\varphi(Ne_1)=1\), so \(T(e_1)\) is a unit since \(I\) is nilpotent. As \(x_1e_1\in Z\), the ideal \(T(Z)\) contains \(x_1\). For \(i>1\) it also contains \(x_iT(e_1)+x_1T(e_i)\), the image of \(x_ie_1+x_1e_i\in Z\). Hence \(T(Z)=I\), using \(Z\subseteq I^{\oplus d}\) for the reverse inclusion. It follows that
\[
                [G_1:U]=[Z:L]\ge |I|=2^{h-1}.
\]
Thus smaller indices cannot recover \(H\) by intersection. The intersection of any collection of the \(LH\) is \((\bigcap L)H\), and likewise for \(LJ\). The same lower bound therefore holds for \(J\).
\end{proof}

\medskip\noindent\textbf{The degree-\(32\) pair.} For \(d=2\) the group has order \(128\). The two degree-\(32\) fields satisfy \(\prof_{31}(E)=\prof_{31}(F)\), and both are generated in degree eight. In particular no single automorphism of \(M/\Q\) can implement the matching \eqref{e:matching} for all proper subfields, since it would then send \(E\) onto \(F\).

Here is the complete count of the proper subfields on either side, including the base field.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\hline
Degree over \(\Q\) & \(\ 1\) & \(\ 2\) & \(\ 4\) & \(\ 8\) & \(\ 16\)\\
Number of subfields & 1 & 7 & 7 & 7 & 3\\
\hline
\end{tabular}
\end{center}
To verify the count, put \(x=x_1,\ y=x_2\). The following five independent vectors form a basis of \(Z\) by \eqref{e:zsize}:
\[
         (x,0),\quad (y,x),\quad (0,y),\quad (xy,0),\quad (0,xy).
\]
Write \(C\) for the span of the last two. Multiplication by \(x\) and by \(y\) sends a vector with first three coordinates \((a,b,c)\) to \((b,c)\) and \((a,b)\), respectively, in \(C\). If a stable subspace \(L\) contains \(C\), then \(L/C\) is any subspace of \(\F_2^3\), giving \(1,7,7,1\) choices in dimensions \(2,3,4,5\) of \(L\).

If \(L\ne0\) does not contain \(C\), then \(D=L\cap C\) is a line by \eqref{e:fixed}. For each of the three lines \(D\), the conditions \((b,c),(a,b)\in D\) cut out a line in \(\F_2^3\). Thus either \(L=D\), or \(L\) projects onto that line with two choices of lift modulo \(D\), one for each element of \(C/D\). This adds three spaces of dimension one and six of dimension two. The corresponding field has degree \(2^{5-\dim L}\), giving the table.

\subsection{Two actions of a group of order two}

For an abelian profinite group \(A\) of finite exponent \(e\), one has
\[
                         b(A)=c(A)=q(e).
\]
The upper bound follows by detecting a nonzero class in a finite abelian quotient. For the lower bound, if \(q(e)>1\), some finite quotient of \(A\) has exponent divisible by \(q(e)\). Otherwise \(e/p\) would annihilate all finite quotients for the prime \(p\) below \(q(e)\). A cyclic quotient of order \(q(e)\) therefore exists. Its nontrivial subgroups all contain the unique subgroup of order \(p\).

\begin{proposition}\label{p:dih}
Let \(C_2\) act by inversion on \(A\). Then
\[
               b(A\rtimes C_2)=c(A\rtimes C_2)=\max\{2,q(e)\}.
\]
\end{proposition}
\begin{proof}
It suffices for the upper bound to take \(A\) finite. Indeed, for open \(H,J\) in the semidirect product, \(H\cap J\cap A\) is open, normal and invariant under inversion, and the quotient has the same form. A subgroup with intersection \(W\) in \(A\) is either \(W\) or
\[
                  H(W,v)=W\ \cup\ (W+v)\tau ,
\]
where \(\tau\) denotes the nonidentity element of the complement. Conjugation fixes \(W\) and changes \(v\) to \(\pm v+2a\) with \(a\in A\). Consequently
\[
 H(W_2,v_2)\subc H(W_1,v_1)
 \quad\Longleftrightarrow\quad
 W_2\le W_1,\qquad v_2-v_1\in W_1+2A .
\]
Suppose \(J\nsubc H\) and set \(W=H\cap A\). If \(H\le A\) and \(J\not\le A\), take \(U=A\). If \(J\cap A\not\le W\), detect a missing element by a primary character of \(A/W\) and let \(W'\) be its kernel pulled back to \(A\). Use \(H(W',v)\) for \(H=H(W,v)\), or \(H(W',0)\) if \(H=W\). The index is at most \(q(e)\). The remaining failure is the coset condition in the display. Detect the difference by a character of \(A/(W+2A)\) to \(C_2\), and use \(H(W',v_1)\) with the corresponding pulled-back kernel. This costs index two. The lower bounds follow from the quotient \(C_2\) and Lemma~\ref{l:hereditary} applied to \(A\).
\end{proof}

\begin{example}\label{ex:rad}
Let \(\ell_j\) run through the odd primes. Then
\[
            M=\Q(i,\sqrt[4]{\ell_j}: j\ge1)
             \quad\text{satisfies}\quad b(M/\Q)=c(M/\Q)=4 .
\]
Indeed the prime valuations in \(\Q(i)\) over the distinct \(\ell_j\) show that their classes generate a direct sum of cyclic groups of order four modulo fourth powers. At the stage with \(n\) radicals, Kummer theory gives kernel \(C_4^n\) over \(\Q(i)\). Complex conjugation fixes the positive real roots and acts by inversion on the kernel. These descriptions are compatible under restriction. Apply Proposition~\ref{p:dih} to \((\prod_{j\ge1}C_4)\rtimes C_2\).
\end{example}

Even at abelian index two, other involutions allow the ratio \(c/b\) to be arbitrarily large.

\begin{proposition}\label{p:swap}
Let \(p<r\) be odd primes, \(A=\F_p^2\oplus\F_r^2\), and let an involution \(\tau\) swap the two coordinates in each summand. For \(G=A\rtimes\langle\tau\rangle\),
\[
                           b(G)=2r,\qquad c(G)=2pr .
\]
\end{proposition}
\begin{proof}
If \(H\le A\), one missing element in \(A\) can be detected in \(A/H\) at cost at most \(2r\) in \(G\). For \(J\le A\) with \(J\nsubc H\) one must exclude both \(J\) and \(\tau J\tau^{-1}\). Choose one missing element from each and one nonzero primary component of each image in \(A/H\). On the same component a single functional detects both, by the two-subgroup argument in Proposition~\ref{p:pupper}. On different components use one functional each. The total index is at most \(2pr\). An element or subgroup outside \(A\) is excluded by \(A\).

If \(H\not\le A\), then \(W=H\cap A\) is \(\tau\)-invariant and \(H\) is conjugate to \(W\rtimes\langle\tau\rangle\). Indeed, writing a lift as \(v\tau\), one has \(v+\tau v\in W\), so \(v\) modulo \(W\) is in the minus eigenspace and equals \((1-\tau)(v/2)\) there. The same holds for \(J\) projecting onto the complement. Thus \(J\nsubc H\) requires \(J\cap A\not\le W\). A missing vector can be detected on a plus or minus eigenspace of a primary component of \(A/W\) by a functional with invariant kernel. Enlarging \(W\) to the inverse image of this kernel yields a separating overgroup of index at most \(r\). For generation, after normalizing \(H\) as above, an excluded element \(v\) or \(v\tau\) has \(v\notin W\). The same functional construction excludes it at cost at most \(r\).

Use \(e_1,e_2\) for the coordinate vectors in either summand. The subgroup \(\F_p^2\oplus\langle e_1\rangle_r\) has index \(2r\), and every strict overgroup contains \(A\), proving the lower bound for \(b\). For \(c\) take
\[
       H=\langle e_1\rangle_p\oplus\langle e_1\rangle_r,\qquad
       J=\langle e_1\rangle_p\oplus\langle e_2\rangle_r .
\]
Neither conjugate of \(J\) lies in \(H\). Any strict enlargement in \(A\) fills at least one primary component and hence contains a conjugate of \(J\). An enlargement outside \(A\) contains \(H+\tau H\tau^{-1}=A\). Only \(H\) itself separates, at index \(2pr\).
\end{proof}

\subsection{Number fields and torsion fields}

\begin{corollary}\label{c:arith}
If \(k\) is a number field, bounded recognition for \(M/k\) is equivalent to the existence of an open abelian subgroup in \(\Gal(M/k)\) together with uniformly bounded local degrees. It implies the Northcott property for \(M\).

Fix an integer \(e\ge1\). If \(k/\Q\) is finitely generated and \(X/k\) is an abelian variety, the Galois subextensions of the torsion field \(k(X_{\rm tors})/k\) whose Galois groups have exponent at most \(e\) have a common recognition bound. For an individual Galois subextension, bounded recognition is therefore equivalent to finite exponent.
\end{corollary}
\begin{proof}
For number fields use Checcoli's equivalence of finite exponent and uniformly bounded local degrees \cite[Theorem~1.2]{Che}, the finite case being immediate. When recognition is bounded, Theorem~\ref{t:main} makes \(M\) abelian of finite exponent \(e'\) over a number field \(K\). Every finite subextension over \(K\) is a compositum of cyclic extensions of degrees at most \(e'\). Thus \(M\) lies in the maximal abelian subextension of the compositum of all extensions of \(K\) of degrees at most \(e'\). By Bombieri and Zannier \cite[Theorem~1]{BZ}, this field contains only finitely many elements of bounded absolute Weil height for each height bound.

For the second assertion, Checcoli and Dill \cite[Theorem~1]{CD} over number fields and Gajda and Petersen \cite[Corollary~1.5]{GP} over finitely generated extensions of \(\Q\) supply a single finite extension \(K/k\) such that all the fields \(M\) in question lie in \(K^{\rm ab}\). Enlarge \(K\) to its normal closure if necessary, which preserves abelianness after base change. Then
\[
             \Gal(M/M\cap K)\simeq\Gal(MK/K)
\]
is abelian, normal, of index at most \([K:k]\) and of exponent at most \(e\). If its exponent is \(n\), use \(q(n)\le n\le e\) in Corollary~\ref{c:general} to obtain a common bound. The converse follows from Theorem~\ref{t:main}.
\end{proof}

The Northcott implication has no converse, even with uniformly bounded local degrees. Checcoli and Widmer \cite[\S5]{CW} construct a Galois extension of \(\Q\) with the Northcott property and unbounded generation degree. It is a compositum of Galois extensions whose groups have the same prime exponent, so its local degrees are uniformly bounded. Its recognition degree is infinite by Proposition~\ref{p:transfer}.

\Needspace{14\baselineskip}\begingroup\small
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\endgroup
\clearpage
\renewcommand{\bibfont}{\fontsize{10.5pt}{13.8pt}\selectfont}
\setlength{\bibsep}{4.5pt plus 1pt}

\end{document}